\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,pdftitle={Ergodic components of area for rational maps whose Julia set is the sphere},
 pdfauthor={Xuyang Peng}]{hyperref}
\setlist[enumerate]{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\sph}{\widehat{\C}}
\newcommand{\M}{\mathcal M}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\mc}{\mathcal M_d}

\newcommand{\suppb}{\operatorname{supp}\mu_{\mathrm{bif}}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\dd}{\operatorname{dist}}
\newcommand{\hd}{\dim_{\mathrm H}}

\newcommand{\crit}{\operatorname{Crit}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Ergodic components of area for rational maps\\whose Julia set is the sphere}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For every $d\ge 2$ and $1\le k\le 2d-2$ we construct a rational map of
degree $d$ whose Julia set is the whole sphere and whose spherical area
class has exactly $k$ ergodic components. They are the basins of disjoint
Cantor sets on which the map acts by adding machines. Each basin has
positive area in every open disk. We can prescribe which of the $2d-2$
simple critical points tend to each Cantor set, keeping all critical orbits
pairwise disjoint. In every open set meeting the support of the bifurcation
measure, the locus of these examples in the support has Hausdorff dimension
at least $2(2d-2-k)+k\delta$ for an absolute $\delta>0$.
The construction uses $k$ quadratic returns with positive-area Feigenbaum
models. We obtain two real dimensions for each remaining critical point by
solving for its landing position in a moving Julia set.
A symmetric construction gives $2d-2$ components of equal area in every degree.
\end{abstract}

\section{Introduction}

If the Julia set of a rational map $f$ is the whole sphere $\sph$,
every open disk contains a point with dense forward orbit. Is $f$ ergodic for area?
This is part of Ma\~n\'e's Conjecture~III \cite[p.~460]{Mane} and
a question of Sullivan communicated by Herman \cite[Problem~2.81]{HL}.
Lyubich also asked whether almost every orbit is dense, whether area
is conservative, and whether the number of ergodic components
is at most $2\deg f-2$ \cite[Problems 2 and 3, pp.~26--27]{Problems}.
We realize every count from one to this proposed bound. The universal upper bound is left undecided.

Let $m$ be normalized spherical area. A nonconstant rational map preserves
null sets in both directions. An \emph{ergodic component} is a completely
invariant set $B$ of positive area on which every measurable $D\subset B$
with $f^{-1}D=D$ modulo $m$ is null or conull in $B$. We count components
modulo null sets and write $\omega_f(z)$ for the set of subsequential
limits of the iterates of $z$ as time tends to infinity.

\begin{mainthm}\label{thm:components}
Let $r=2d-2$, where $d\ge 2$, and let $1\le k\le r$.
Fix a surjection $\tau:\{1,\ldots,r\}\to\{1,\ldots,k\}$ and an integer
$M\ge1$. There is a degree-$d$ rational map $f$ with $J(f)=\sph$ and
the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are pairwise disjoint invariant Cantor sets $X_1,\ldots,X_k$
of area zero, each carrying an adding machine. The basins $B_i=\{z\in\sph:\omega_f(z)=X_i\}$ are the $k$ ergodic components of area. Each $B_i$ has positive area in
every open disk, and their union has full area.
\item The critical points $c_1,\ldots,c_r$ are simple and have pairwise
disjoint forward orbits. Each $X_i$ contains exactly one critical point,
and $c_j\in B_{\tau(j)}$ for every $j$.
\item All periodic points are repelling, and $f$ carries no measurable
invariant line field. For every divisor $q$ of $M$, the map $f^q$ has
exactly $qk$ ergodic components of area.
\end{enumerate}
\end{mainthm}

An adding machine here is translation by one on an infinite inverse
limit of finite cyclic groups with the natural reduction maps. It is
minimal and uniquely ergodic. For every $z\in B_i$, the empirical
measures of $z$ converge to the unique invariant probability on $X_i$.
Indeed, any weak limit is invariant and supported on $X_i$.

For the recurrence question, take a disk $D$ whose closure misses all
the $X_i$. Almost every orbit visits $D$ only finitely often. In fact
\[
                 W=D\setminus\bigcup_{n\ge1} f^{-n}D
\]
has positive area. Almost every point of $D$ belongs to some $f^{-j}W$
by considering its last visit, and preimages of null sets are null.
Thus even for $k=1$ the ergodic action fails both assertions in
Lyubich's Problem~2, with conservativity understood there in the
sense of forward Poincar\'e recurrence. Sullivan's Julia recurrence
theorem \cite[Theorem~2]{Sul} concerns the larger equivalence classes
defined by $f^a(x)=f^b(y)$ for some $a,b\ge0$. A Borel set meeting
each such class at most once is null. In particular, $W$ must contain distinct points whose orbits meet after their last visits to $D$.

\begin{mainthm}\label{thm:equal}
In every degree $d\ge2$ one can take $k=2d-2$ in
Theorem~\ref{thm:components} with all components of equal area.
In degree two this can be done in the family $a(z+1/z)$ with $a$
arbitrarily close to $i/2$. For $k=2$ in any degree, the two areas can
be prescribed as $\alpha$ and $1-\alpha$ for any $0<\alpha<1$.
\end{mainthm}

Let $\mc$ be the moduli space of degree-$d$ rational maps under
M\"obius conjugacy, with the local quotient metric in orbifold charts.
Write $\mu_{\mathrm{bif}}$ for its bifurcation measure, the top exterior
power of $dd^c$ of the Lyapunov exponent for the measure of maximal
entropy. All the properties in Theorem~\ref{thm:components} are
invariant under M\"obius conjugacy, with a suitable labeling of the
critical points.

\begin{mainthm}\label{thm:dimension}
There is an absolute constant $\delta>0$ with the following property.
For fixed $d,k,\tau,M$ as in Theorem~\ref{thm:components}, let
$\mathcal E$ be the locus of its conclusions in $\mc$. If $O\subset\mc$
is open and meets $\suppb$, then
\[
          \hd\bigl(O\cap\suppb\cap\mathcal E\bigr)
                \ \ge\ 2(r-k)+k\delta .
\]
\end{mainthm}

We take $\delta$ to be the Hausdorff dimension of a fixed Cantor set
of positive-area Feigenbaum
parameters from Avila and Lyubich
\cite{ALarea}. The two terms in the bound come from different uses of
positive area. The $k$ recurrent critical points specify $k$ quadratic
models. Each other critical point lands in the dynamical plane of its
assigned model. Its landing position can vary over a set of positive
planar area, even after imposing the dependence of that plane on all
the parameters.

\subsection*{Prior work}
Rees \cite{Rees} proved that ergodic rational maps have positive
parameter volume in every degree. The ergodic-or-attracting alternative
of Lyubich and McMullen, in the form of \cite[Theorem~3.9]{CD}, leaves
room for a different regime. Even when $J(f)=\sph$, almost all points
can be attracted to the postcritical set. We arrange for several
separate parts of that set to attract positive area.

The assertion that transitivity and area nonergodicity coexist for
rational maps is due to van Strien \cite[Theorem~1.1]{VS}. He stated
the existence of two intermingled basins of null Cantor sets with
full-area union, and proposed arbitrarily many basins in the discussion
following the theorem. He also stated the existence of an ergodic
example attracted almost everywhere to a null Cantor set
\cite[Theorem~1.2]{VS}. The case $k=1$ of Theorem~\ref{thm:components}
realizes this assertion in every degree. His two-basin construction uses symmetric copies of real Fibonacci dynamics of high critical order. Both rational arguments rely on a positive-area claim whose proof has a gap \cite[pp.~834--835]{VS}. Specifically,
\cite[Theorem~5.1]{VS} uses \cite[Theorem~3.1(5), p.~842]{VS}, whose
proof invokes the main theorem of Nowicki and van Strien \cite{NS}.
The editor's note in \cite{NS} and Buff's corrigendum
\cite[p.~7]{Buff} record the problem. In Buff's account the uniform
tail bound $C/n^2$ in Lemma~11 is replaced by $C/n$, which no longer
gives the required uniform bound on the mean waiting time by summation.

Van Strien subsequently proposed using the positive-area examples of
Buff and Ch\'eritat \cite{BC} in place of the Fibonacci examples
\cite[remark after Theorem~1.6]{VSsurvey}. This requires a change in
the realization of the return, since a conjugacy preserves local degree.
Section~\ref{sec:vs} implements the substitution by varying the scale of
the outer factor in his family and sending the high-order critical point
to a simple one. With the Feigenbaum input this gives all the rational
conclusions of \cite[Theorem~1.1]{VS}. Our main results address the
exact number of ergodic components at fixed degree, their critical
orbits, and the size of the corresponding loci.

McMullen \cite{Univ} constructed small Mandelbrot sets near
bifurcations. Gauthier \cite[Theorem~3.1]{Gau} obtained simultaneous
hybrid realizations under transverse critical relations. His embeddings
allow separate return times and depend holomorphically on the free
parameters for fixed quadratic models. For products of $k$ Mandelbrot boundaries he gives dimension
estimates and uses approximation by preperiodic parameters to obtain
membership in the support of the $k$th bifurcation current
\cite[\S\S3.2--3.3]{Gau}. His transfer map in \cite[\S4.2]{Gdim}
solves critical orbit equations with targets in moving hyperbolic sets
and gives an inverse H\"older estimate.
Here we use a common return time and require the remaining critical points
to land in the Julia sets of the chosen returns. We prove positive
volume for these landing choices and membership in the support of
the bifurcation measure on moduli space even when $k<2d-2$.

We use the transversality and support theorems of Buff and Epstein
\cite{BE}. The support itself has full local Hausdorff dimension by
Gauthier \cite{Gdim} and positive volume by Astorg, Gauthier,
Mihalache and Vigny \cite{AGMV}. Our estimate concerns the subset
with prescribed measurable dynamics.

\subsection*{Proof strategy}
Two issues intervene between local hybrid copies and the conclusions.
First, different copies for an iterate could describe the same orbit
of compact sets for the original map. In Section~\ref{sec:transfer}
we use the fact that a quadratic return has only one simple critical point to separate the
minimal postcritical sets through every intermediate iterate. Attraction
to such a cycle forces eventual entry into the corresponding filled
Julia set. This gives the exact component count. Section~\ref{sec:sym}
then proves Theorem~\ref{thm:equal}.

Second, prescribing a landing position changes the return maps
themselves. Sections~\ref{sec:windows} and~\ref{sec:select} construct
a common return time and solve for the quadratic models holomorphically
in all the landing positions. In Section~\ref{sec:volume} we prove that
the implicit choice of points in the moving Julia sets preserves
positive volume. Section~\ref{sec:support} places the resulting maps
in the bifurcation support and proves the dimension estimate.

\section{From quadratic returns to ergodic components}\label{sec:transfer}

\subsection{The quadratic models}
Write $D_R=\{z\in\C:|z|<R\}$ and $\M$ for the Mandelbrot set.
A quadratic-like map is a proper holomorphic map $g:U\to V$ of
degree two between topological disks with $U\Subset V$. Its filled
Julia set consists of the points which remain in $U$ under iteration.
A hybrid conjugacy is a quasiconformal conjugacy near the filled Julia
sets whose complex dilatation vanishes almost everywhere on the filled
Julia set \cite{DH}. We use in particular that quasiconformal maps and
their inverses preserve null sets.

Fix a compact Cantor set $E\subset\M$ of Hausdorff dimension
$\delta>0$ as in the construction between Theorems 1.1 and 1.2 of
\cite{ALarea}. Take a finite collection of at least two of the primitive
combinatorics there and the parameters coded by their one-sided
sequences. The parameters have bounded combinatorics and a priori
bounds, and every corresponding quadratic polynomial
$p_\zeta(z)=z^2+\zeta$ has a positive-area Julia set.

Here are the facts about these models that we need. For $\zeta\in E$
write $K=K(p_\zeta)$ and
\[
             A=\overline{\{p_\zeta^n(0):n\ge1\}}.
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K=J(p_\zeta)$, every finite periodic point is repelling, and
$A$ is a null Cantor set containing $0$ on which $p_\zeta$ acts as an
adding machine.
\item The area class on $K$ is ergodic. Almost every point of $K$
tends in distance to $A$.
\item There is no invariant line field on $K$, and
$\zeta\in\partial\M$.
\end{enumerate}

We give the details for the whole set $E$. Theorem and lemma numbers for \cite{ALdim,ALarea} refer to the linked preprints.
The periodic-point and empty-interior assertions follow from
\cite[Theorem~8.1]{CD}. The primitive renormalizations have disjoint
little Julia sets and are simple in the terminology of \cite[\S7.3]{CD}.
The pre-renormalizations of \cite[Lemma~2.3]{ALdim} have fundamental
annuli of modulus bounded below whose closures miss $A$. In fact if
$p_\zeta^s:U'\to V'$ is such a restriction, the points of $A\cap V'$
lie in $U'$ and stay there under $p_\zeta^s$, by forward invariance
of $A$. Thus they lie in the central little filled Julia set. The
other postcritical pieces lie in the disjoint translates. This gives
the unbranched condition of \cite[\S10.1]{CD}. By
\cite[Theorems 10.7 and 9.4]{CD} the polynomial is robust and the
action on $A$ has the asserted form. The central critical point is
recurrent, as also expressed in \cite[\S2.6]{ALdim}.

Planar area restricted to $K$, after normalization, is a
$2$-conformal measure by change of variables on injective sets.
Prado's theorem \cite{Prado}, in the Feigenbaum formulation of
\cite[Theorem~2.9]{ALdim}, gives ergodicity. The alternative
\cite[Theorem~3.9]{CD} applied to the polynomial gives attraction to
$A$, since infinity is in the Fatou set and $K$ is bounded. Finally
robust rigidity \cite[Theorem~1.7]{CD} excludes invariant line fields.
The polynomial has no finite attracting cycle, so
\cite[Theorems 4.7 and 4.9]{CD} place $\zeta$ on the boundary of $\M$.

\subsection{A criterion for a common return time}

Let $f$ be rational of degree at least two. Suppose that for some
$N\ge1$ there are quadratic-like restrictions of $f^N$ with pairwise
disjoint filled Julia sets $K_i$, $1\le i\le k$, hybrid conjugate to
$p_{\zeta_i}$ with $\zeta_i\in E$. Assume that the critical point
$c_i$ of the $i$th restriction is a critical point of $f$ itself.
Write $A_i$ for the copy of the planar postcritical set $A$ in $K_i$.
Thus $c_i\in A_i$. Set
\[
       A_{i,j}=f^j(A_i)\quad (0\le j<N),\qquad
       X_i=\bigcup_{j=0}^{N-1}A_{i,j}.
\]

\begin{lemma}\label{lem:separation}
The $kN$ sets $A_{i,j}$ are pairwise disjoint. Each $X_i$ is a null
Cantor set on which $f$ acts as an adding machine, with $c_i$ its only
critical point of $f$.
\end{lemma}

\begin{proof}
For $0<j<N$ one has
\begin{equation}\label{eq:avoid}
                   f^j(K_i)\cap\crit(f)=\varnothing .
\end{equation}
Indeed, if $f^j(z)$ were critical with $z\in K_i$, then $z$ would be
the unique critical point $c_i$ of the quadratic-like restriction.
The local degree of $f^N$ at $z$ would then be at least four by
multiplicativity, a contradiction.

Each $A_{i,j}$ is minimal for $f^N$, as a factor of $A_i$.
Two intersecting minimal sets coincide. If two indices $j$ differ,
advance the larger one to index zero. The resulting equality would place a critical point in $f^a(K_i)$ for some $i$ and $0<a<N$, contrary to
\eqref{eq:avoid}. For equal indices, advancing both to zero gives
the claim by disjointness of the $K_i$.

Since $f^N$ acts injectively on $A_i$, each $f^j|_{A_i}$ is a
homeomorphism onto its image. The sets $A_{i,j}$, which we call phases, are null by quasiconformal and holomorphic change of variables. If the adding machine on $A_i$
is given by cyclic quotients of orders $s_h$, that on $X_i$ has
orders $Ns_h$. Namely, a point $f^j(z)$ with $z\in A_i$ and coordinate
$a_h$ has coordinate $Na_h+j$ modulo $Ns_h$. These coordinates give
the desired conjugacy. The zero phase contains only one critical point
of $f$ since the restriction has degree two.
\end{proof}

\begin{proposition}\label{prop:transfer}
Suppose in addition that every other critical point tends in distance
to one of the $X_i$ or eventually lands on a repelling cycle.
Then $J(f)=\sph$, all cycles are repelling, and $f$ has no measurable
invariant line field. The sets $B_i$ of Theorem~\ref{thm:components}
are exactly the area components. For $q\mid N$, each $B_i$ splits into
exactly $q$ components for $f^q$, each of positive area in every open disk.
\end{proposition}

\begin{proof}
\emph{The Fatou set.}
Let $Y$ be the union of all $X_i$ and the finitely many repelling
cycles hit by the other critical points. The postcritical set
\[
 \Pcal(f)=\overline{\bigcup_{n\ge1} f^n(\crit(f))}
\]
contains $Y$ by minimality. The remaining points of $\Pcal(f)$
are isolated in it, since outside $Y$ there are only finitely many
orbit tails accumulating on $Y$. Thus $\Pcal(f)$ is totally
disconnected and every periodic point in it is repelling.
By \cite[Theorem~3.2 and Corollary~3.7]{CD}, attracting and parabolic
cycles would lie in $\Pcal(f)$, as would the boundary of any Siegel
disk or Herman ring. Such a boundary contains a nondegenerate continuum.
This rules out all Fatou components. The same corollary puts any
indifferent cycle in the Julia set into $\Pcal(f)$, proving the
periodic-point assertion.

\emph{Exhaustion by basins.}
By minimality, $B_i$ is precisely the set of points satisfying
$\dd(f^n z,X_i)\to0$. These are disjoint, completely invariant
Borel sets. Almost every point of $K_i$ tends to $A_i$ under $f^N$
by the quadratic model and hence belongs to $B_i$. In particular,
$m(B_i)>0$.

If $f$ is ergodic, positivity and invariance force $k=1$ and $m(B_1)=1$. Otherwise
\cite[Theorem~3.9]{CD} gives $\omega_f(z)\subseteq\Pcal(f)$ almost
everywhere. The sets $f^n(\Pcal(f))$ lie in arbitrarily small
neighborhoods of $Y$ for all sufficiently large $n$, by the condition
on the finitely many critical orbits. Since $f(\omega_f(z))=\omega_f(z)$,
we obtain $\omega_f(z)\subseteq Y$. A finite collection of disjoint
forward invariant compact sets admits disjoint neighborhoods such
that the image of each misses all the other neighborhoods. An orbit
approaching their union must therefore approach just one of the sets.
An orbit approaching a repelling cycle lands on it, which accounts
for only countably many starting points. This proves exhaustion.

\emph{Entry into the filled Julia sets.}
Suppose $z\in B_i$. For all large $t$, the closest phase $A_{i,j(t)}$
to $f^t z$ is unique and $j(t+1)=j(t)+1$ modulo $N$. Indeed, any
inconsistent pair recurring infinitely often would contradict
continuity after passage to a limit in the first phase.
At all sufficiently late visits to phase zero the orbit is in the
domain of the $i$th quadratic-like restriction. Starting at such
a visit, every $N$th iterate is in that domain. The starting point
of this subsequence belongs to $K_i$ by definition. Consequently
\begin{equation}\label{eq:saturation}
                 B_i=\bigcup_{t\ge0} f^{-t}(K_i)\pmod m.
\end{equation}

\emph{Ergodicity and rigidity.}
A set invariant modulo zero under $f^{-1}$ restricts on $K_i$ to a
set invariant modulo zero under the return. By ergodicity on the
quadratic model it is null or conull in $K_i$, and
\eqref{eq:saturation} gives the same conclusion on $B_i$.
One may equivalently work with exact invariance, replacing a set $D$
invariant modulo zero by $\liminf_{n\to\infty}f^{-n}D$.
An invariant line field with positive-area support would likewise
restrict to a return-invariant field with positive-area support
on some $K_i$. Its pullback by the hybrid conjugacy would contradict
robust rigidity. The differential of that conjugacy exists, is
nonzero and is complex linear almost everywhere on the model Julia
set. Null exceptions can be removed together with their forward and
backward orbits.

\emph{Powers.}
For $q\mid N$, partition $B_i$ by the eventual value of $j(t)-t$
modulo $q$. Each class is completely invariant under $f^q$.
The class of zero contains almost all of $K_i$, and every point
of this class enters $K_i$ at a time divisible by $q$. The preceding
argument with the return $(f^q)^{N/q}$ proves ergodicity there.
The image of this class under $f^j$ is the whole class of $j$
because every preimage has the corresponding phase offset. Images
and preimages preserve null sets, so these classes are also ergodic
and have positive area. Finally, the forward images of any open disk
under the iterates of $f^q$ omit at most two points by Montel's
theorem and $J(f^q)=\sph$. A completely invariant set of positive area
must therefore meet that disk in positive area.
\end{proof}

\section{Symmetry and the sizes of the components}\label{sec:sym}

We recall the special case of McMullen's universality theorem
\cite[\S2 and Theorems 3.1, 4.1]{Univ} that we use. Consider a
holomorphic one-parameter family $g_t$ with a marked simple critical
point $c(t)$. Suppose that at $t_0$ the critical value is a repelling
fixed point and $c(t_0)$ has infinitely many unramified preimages
under iterates of $g_{t_0}$. Suppose also that the fixed-point
relation of the critical value does not persist. These are the
degree-two conditions M1--M4 of \cite{Univ}. The marked point is
active, meaning that the functions $t\mapsto g_t^n(c(t))$ do not
form a normal family near $t_0$, since the landing on the repelling
cycle is nonpersistent.
For each $\zeta\in\M$ there are parameters $t_n\to t_0$,
one for every sufficiently large $n$, for which $g_{t_n}^n$ has a quadratic-like restriction
about $c(t_n)$ hybrid equivalent to $p_\zeta$. Its filled Julia set
shrinks to $c(t_0)$ in the original coordinates. The simplicity
condition is local at the marked point, and $g_t$ itself may have
higher degree.

\subsection{Two components in degree two}
Take $f_a(z)=a(z+1/z)$, $a_0=i/2$. At $a_0$ the critical orbits are
\[
               \pm1\longmapsto\pm i\longmapsto0
                     \longmapsto\infty\longmapsto\infty .
\]
The multiplier at infinity is $1/a_0$. Moreover
\[
 f_a^2(1)=2a^2+\tfrac12,\qquad
 \left.\frac{d}{da}\frac{1}{f_a^3(1)}\right|_{a=a_0}=4 .
\]
Thus for $g_a=f_a^3$ the critical point $1$ is simple near $a_0$
and its critical value crosses the repelling fixed point at infinity.
All iterated preimages of $1$ are unramified at $a_0$, since $1$
is outside the postcritical set. Choose $\zeta\in E$ and apply the
theorem with $n$ a large multiple of $M$. Odd symmetry gives
another copy at $-1$, disjoint from the first one. The two critical
orbits stay in the two disjoint cycles of Cantor sets by
Lemma~\ref{lem:separation}. Proposition~\ref{prop:transfer} applies
with $N=3n$, and $z\mapsto-z$ exchanges the basins isometrically.

\subsection{Equal areas in every degree}
Put $D=d-1$ and consider
\[
             f_t(z)=z\,\frac{z^D+t}{t z^D+1}.
\]
Near $t=i$ the degree is $d$. The map commutes with both
$z\mapsto e^{2\pi i/D}z$ and $z\mapsto1/z$, which generate a group
of $2D$ spherical isometries. The critical equation, with $w=z^D$, is
\[
          t w^2+\big[D+1+(1-D)t^2\big] w+t=0 .
\]
At $t=i$ its discriminant is $4D^2+4$. The roots remain distinct,
nonzero and reciprocal on a small parameter disk. The critical
points are simple and form one free orbit of the group.

The multiplier of the fixed point $0$ is $t$, so at $i$ it is
indifferent and does not remain indifferent locally. By the stability
criterion \cite[Theorem~4.2]{CD}, some marked critical point is
active at $i$. The symmetry makes them all active. By
\cite[Proposition~2.1]{Univ}, there is a nearby parameter $t_0$
at which a marked critical point $c$ lands on a repelling cycle.
Every critical point then does so. No positive iterate of any critical
point is critical. Indeed, $f_{t_0}^j(c)=h(c)$ with $h$ in the group
and $j>0$ would imply $f_{t_0}^{j\operatorname{ord}(h)}(c)=c$.

Take $L$ a sufficiently large multiple of the period of the cycle.
Then $g_t=f_t^L$ and $c(t)$ satisfy the conditions above at $t_0$.
The critical point is simple for this iterate and outside its postcritical set, so every iterated preimage is unramified. Persistence of the fixed-point relation would,
by the identity theorem, give $f_t^{2L}(c(t))=f_t^L(c(t))$ on the
original parameter disk, contradicting activity at $i$.
Use the same choice of $\zeta,n$ as before. Translating the shrinking
filled Julia set by the group gives $2D$ disjoint copies for the
common return $N=Ln$. Proposition~\ref{prop:transfer} gives all
the required properties, and transitivity of the group on the
basins gives their equal areas.

\subsection{Two prescribed areas}
Given any two-component example, let $x$ be a spherical density point
of one basin. There are M\"obius maps $h_\epsilon$ for which
$(h_\epsilon)_*m$ gives this basin mass tending to one. In rotated
coordinates with $x=0$, use $z\mapsto\epsilon z$. On $D_{R\epsilon}$
the pushed density relative to planar area is $O(\epsilon^{-2})$,
while the complement of the basin there has area $o(\epsilon^2)$
for fixed $R$. The mass outside the disk tends to zero as $R\to\infty$
uniformly in $\epsilon$. Applying the argument to the other basin
and using continuity of $h\mapsto h_*m$ in total variation and
connectedness of the M\"obius group gives every intermediate
mass. Conjugate $f$ to $h^{-1}fh$. This proves the last assertion of
Theorem~\ref{thm:equal} once Theorem~\ref{thm:components} is established.

\section{Return maps and critical landing positions}\label{sec:windows}

We now construct the families for Theorems~\ref{thm:components}
and~\ref{thm:dimension}. Relabel the critical points so that
$\tau(i)=i$ for $1\le i\le k$, and put $l=r-k$.
The initial $k$ critical points will be the critical points of the
returns. For the other $l$ points we keep track of the position at
which each enters the corresponding return chart.

\begin{proposition}\label{prop:window}
In any open set $O$ as in Theorem~\ref{thm:dimension} there is a
sequence of families $f=f_n(u,v)$ in a local transverse slice to
M\"obius conjugacy, with parameters
\[
        (u,v)\in D_{64}^k\times D_{64}^l ,
\]
and common return times $N=N_n\to\infty$ divisible by $M$.
The parameter maps into the slice are locally biholomorphic, with
$[f]\in O$. There are affine maps $L_i$ taking $0$ to $c_i(f)$,
depending holomorphically on the parameters, such that the disks
$L_i(\overline D_{12})$ are disjoint and avoid all other critical
points. Uniformly on the parameter polydisk,
\begin{align}
 H_{i,u,v}(w)&=L_i^{-1} f^N L_i(w)=w^2+u_i+o(1)
                       && (|w|\le12,\ i\le k),\label{eq:return}\\
 H_{i,u,v}'(0)&=0 &&(i\le k),\nonumber\\
 f^N(c_j)&=L_{\tau(j)}(v_{j-k}) &&(k<j\le r).\label{eq:landing}
\end{align}
\end{proposition}

\begin{proof}
\emph{Coordinates.}
By the Main Theorem of Buff and Epstein \cite{BE}, we can choose
$[f_0]\in O$ in their set $X_d^*$. Thus $f_0$ is postcritically
finite, is not a flexible Latt\`es map, and has simple critical points
disjoint from its postcritical set. Choose a sufficiently large
integer $T$ divisible by $M$ and by all postcritical periods. Then
$f_0^T(c_j)=p_j$ is a repelling fixed point of $f_0^T$. The points
$p_j$ need not be distinct. Continue them as $p_j(f)$ and the
critical points as $c_j(f)$ near $f_0$. Use an affine coordinate in
which these finitely many points are finite.

On a complex slice transverse to the conjugacy orbit at $f_0$,
\begin{equation}\label{eq:coord}
       t_j(f)=f^T(c_j(f))-p_j(f),\qquad 1\le j\le r ,
\end{equation}
are local coordinates by \cite[Theorem~1]{BE}. We work in a small
closed coordinate ball, with all fixed holomorphic data defined on
a larger ball. The slice can be taken invariant under the finite
stabilizer of $f_0$, using linearizing coordinates for the finite
action and an invariant complement to the orbit tangent space.
We return to the finite quotient in Section~\ref{sec:support}.

\emph{Choosing inverse branches.}
Take small disjoint disks $V_i$ about $c_i(f_0)$ for $i\le k$.
For each $j\le r$ choose a small disk $W_j$ about $p_j$ on which
the inverse branch $h_{j,f}$ of $f^T$ fixing $p_j(f)$ is uniformly
contracting into $W_j$. There is a univalent inverse branch
$\rho_{j,f}$ of $f^{TL}$ from $V_{\tau(j)}$ into $W_j$ for some
common $L$, after shrinking disks and parameter neighborhoods.
In fact, every backward path to $c_{\tau(j)}(f_0)$ is regular.
Some inverse image under iterates of $f_0^T$ lies in $W_j$, since
otherwise all forward iterates of $W_j$ would omit the whole backward
orbit, contradicting Montel's theorem at $p_j$. The chosen finite
paths persist, and appending contracting inverse steps equalizes
their lengths.

Put
\[
 q_j=h_{j,f}^n\circ\rho_{j,f},\qquad N=T(1+L+n).
\]
The branches $q_j$ invert $f^{N-T}$, and $q_j-p_j(f)$ tends uniformly
to zero, also with its first derivatives on slightly smaller disks
and parameter neighborhoods. For $i\le k$ set
\[
   a_i=\tfrac12(f^T)''(c_i),\qquad d_i=q_i'(c_i),\qquad
   s_i=d_i/a_i,\qquad L_i(w)=c_i+s_iw ,
\]
suppressing the dependence on $f$. Since the forward critical
orbits of $f_0$ avoid all critical points at positive times,
$a_i$ stays away from zero. Each $s_i$ is nonzero and tends
uniformly to zero.

\emph{Solving the landing equations.}
Impose
\begin{align}
     f^T(c_i)&=q_i(c_i)+d_i s_i u_i &&(1\le i\le k),
                        \label{eq:retparam}\\
     f^T(c_j)&=q_j\big(L_{\tau(j)}(v_{j-k})\big) &&(k<j\le r).
                        \label{eq:landparam}
\end{align}
Subtracting $p_j(f)$ in each coordinate converts the system to
$t=\Psi_n(t,u,v)$. The right side tends uniformly to zero on the
larger coordinate ball, even for $|u_i|,|v_j|\le65$. Its $t$-derivative
tends to zero on the smaller ball by Cauchy's estimates.
Consequently the system has a unique solution there for all large
$n$. The solution depends holomorphically on $(u,v)$ and tends to
$f_0$ uniformly. At fixed $t$ the derivative of $\Psi_n$ in $(u,v)$
is diagonal and nonsingular by univalence of the $q_j$ and the
choice of $s_i$. Implicit differentiation proves local
biholomorphicity. Equation~\eqref{eq:landparam} gives
\eqref{eq:landing} exactly.

\emph{The return scale.}
The normalized univalent functions
\[
       R_i(z)=\frac{q_i(c_i+s_i z)-q_i(c_i)}{d_i s_i}
\]
are defined on disks centered at zero of radii tending uniformly
to infinity. By the Koebe distortion theorem they converge to the
identity on every fixed disk, and so do their inverses. By
\eqref{eq:retparam} and $a_i s_i=d_i$,
\[
 \frac{f^T(c_i+s_i w)-q_i(c_i)}{d_i s_i}
                  =w^2+u_i+O(|s_i|),\qquad |w|\le12 .
\]
The right side lies in $D_{210}$ for all large $n$. Applying
$R_i^{-1}$ gives precisely $H_{i,u,v}(w)$, since the remaining
$N-T$ steps undo $q_i$. This proves \eqref{eq:return}. The derivative
at zero vanishes because $c_i$ is critical for $f$.
\end{proof}

\section{Selecting the quadratic models}\label{sec:select}

In \eqref{eq:return} each return can depend on all coordinates.
We first straighten one return at a time, keeping the other parameters
fixed. The estimates we need are uniform in these other parameters.

\begin{lemma}\label{lem:select}
For every sufficiently large $n$ and every
$(\zeta,v)\in\M^k\times D_{64}^l$ there is a unique $u=U_n(\zeta,v)$
in $D_3^k$ for which all the returns in \eqref{eq:return}, restricted
as below, are hybrid equivalent to the respective $p_{\zeta_i}$.
The function $U_n$ is continuous and is holomorphic in $v$ for each
$\zeta$. On $\M^k\times\overline D_4^l$ the map
\begin{equation}\label{eq:graph}
              (\zeta,v)\longmapsto (U_n(\zeta,v),v)
\end{equation}
has a H\"older continuous inverse on its image of exponent $1/K_n$,
where $K_n\to1$.
\end{lemma}

\begin{proof}
Fix $i$, write $x=u_i$ and $y=(u_{-i},v)$, and denote the return by
\[
                 H_{x,y}(w)=w^2+x+e(x,y,w).
\]
Here $\partial_w H_{x,y}(0)=0$ and $|e|\le\epsilon_n\to0$ for
$|x|,|w|\le12$ and $\|y\|_\infty<64$.
For $|x|<4$ take the target disk $D_{12}$ and the source
$D_{12}\cap H_{x,y}^{-1}(D_{12})$. This is an analytic family of
quadratic-like maps. Indeed, the annulus $6\le|w|\le12$ maps outside
the target, and Rouch\'e's theorem on $|w|=6$ gives two preimages
counted with multiplicity for each value in the target. The only
critical point in $D_6$ is $0$, simple, by the derivative estimate
on that disk. Both sheets meet at $0$, so the source is connected. It is a disk by Riemann--Hurwitz. The boundaries
are smooth and move locally by the implicit function theorem. For
$3\le|w|\le12$ the modulus grows by at least one, so the filled
Julia sets are in $D_3$.

For fixed $y$, McMullen's perturbation lemma \cite[Lemma~4.2]{Univ}
gives a homeomorphism $\xi\mapsto\phi_i(y,\xi)$ from $\M$ to the
connectedness locus in the $x$-disk. It satisfies
\begin{equation}\label{eq:phiest}
  H_{\phi_i(y,\xi),y}\ \text{is hybrid equivalent to }p_\xi,\qquad
  |\phi_i(y,\xi)-\xi|\le C\epsilon_n .
\end{equation}
It extends to a $K_n$-quasiconformal map of the plane with
$K_n=1+O(\epsilon_n)$ independently of $y$. The locus in the lemma,
defined by nonescape from $D_{12}$, is contained in $D_3$ by the
estimate and coincides there with connectedness for our restrictions.
Uniqueness follows from the uniqueness of the straightening for
connected quadratic-like maps.

For fixed $\xi$, the graph of $y\mapsto\phi_i(y,\xi)$ is analytic
by Douady and Hubbard \cite[Corollary 2 to Proposition 13, p.~313]{DH}
applied to the family in $(x,y)$. Its projection to the $y$-polydisk
is proper since the graph is closed and $|x|\le2+C\epsilon_n<3$.
With the reduced structure it is a finite one-to-one analytic map
onto a smooth base, hence an isomorphism. Thus $\phi_i$ is holomorphic
in $y$. This argument uses analyticity of a \emph{fixed} straightening
fiber. By Cauchy's estimates applied to $\phi_i-\xi$, on
$\|u_{-i}\|_\infty\le4$ its Lipschitz constant in $u_{-i}$ is
$O(\epsilon_n)$, uniformly for all $v$. The same estimate holds in
all of $y$ when $\|y\|_\infty\le4$. Joint continuity follows from
local equicontinuity in $y$ and continuity in $\xi$.

The map
\[
       u\longmapsto
        \big(\phi_i((u_{-i},v),\zeta_i)\big)_{1\le i\le k}
\]
is now a contraction on $\overline D_4^k$ for large $n$, with image
in $D_3^k$. Its fixed point is $U_n$. Uniform convergence of fixed
point iteration gives the stated continuity and holomorphy.

For the inverse estimate, normalized quasiconformal distortion
(Mori's theorem) gives a uniform $1/K_n$-H\"older bound for
$\phi_i(y,\cdot)^{-1}$ on the relevant compact sets. The normalization
is uniform because $0,-1,\infty$ have uniformly separated images
by \eqref{eq:phiest}. For two solutions $(u,v),(u',v')$, put
$y_i=(u_{-i},v)$ and $y'_i=(u'_{-i},v')$. We have
\begin{align*}
 |\zeta_i-\zeta'_i|
  &\le C |u_i-\phi_i(y_i,\zeta'_i)|^{1/K_n}\\
  &\le C\big(|u_i-u'_i|+C\epsilon_n\|y_i-y'_i\|_\infty\big)^{1/K_n}.
\end{align*}
Together with the unchanged $v$ coordinates this proves the lemma.
\end{proof}

We henceforth take $\zeta\in E^k$ and use the parameters
\eqref{eq:graph}. Denote the normalized filled Julia sets by
$J_i(v)$, suppressing $n,\zeta$. Their interiors are empty. In the
original sphere the filled Julia sets are $K_i=L_i(J_i(v))$,
with critical points $c_i=L_i(0)$. They satisfy the return hypotheses
of Section~\ref{sec:transfer}. If we set $v=0$, equation~\eqref{eq:landing}
sends $c_j$ exactly to $c_{\tau(j)}$ for $j>k$. This already yields
the desired number of components. To keep critical orbits disjoint
and obtain the dimension estimate, we will allow a positive volume
of choices for $v$.

\section{Landing in moving Julia sets}\label{sec:volume}

We begin with a fact about holomorphic motions. The parameter and the
list of target points have the same number of coordinates. They are
related by an implicit equation, so a direct application of Fubini
to the separate target sets would not suffice.

\begin{lemma}\label{lem:motion}
Let $Z_1,\ldots,Z_l$ be compact subsets of $D_3$, $l\ge1$.
Suppose $h_j:D_{64}^l\times Z_j\to D_3$ is continuous, holomorphic
in the first variable, and for each fixed parameter extends in the
second variable to a quasiconformal homeomorphism of the sphere.
For $z\in\prod_j Z_j$ the equations
\begin{equation}\label{eq:implicit}
                     v_j=h_j(v,z_j),\qquad 1\le j\le l ,
\end{equation}
have a unique solution $v=\Theta(z)\in D_3^l$. The map $\Theta$ is
a continuous injection. It sends every compact set of positive
$2l$-dimensional volume to a set of positive volume.
\end{lemma}

\begin{proof}
On $\overline D_4^l$ the right side is a contraction in the maximum
norm. Indeed, apply Cauchy's estimate in any complex direction of norm
one to bound its derivative by $3/(64-4)$. This gives uniqueness and
continuity. Injectivity follows from injectivity in each $z_j$ when
$v$ is fixed.

We prove the volume assertion by induction. Write $v=(v',w)$ and
$z=(z',z_l)$. For each $|w|<64$, solve the first $l-1$ equations
to get $v'=V(w,z')$, continuous in both arguments and holomorphic
in $w$ by contraction. For $l=1$ this step is empty. With $z'$ fixed put
\[
                  H(w,z_l)=h_l((V(w,z'),w),z_l).
\]
For $|t|<2$ solve the scalar equation
\begin{equation}\label{eq:diagonal}
                        w=H(tw,z_l).
\end{equation}
Its right side is a contraction on $\overline D_4$ with derivative
bounded by $6/(64-8)$. The solution $w_t(z_l)$ depends holomorphically
on $t$ and is injective in $z_l$. At $t=0$ it is $H(0,z_l)$, which
has a quasiconformal extension. The functions
$w_t\circ w_0^{-1}$ give a holomorphic motion of $w_0(Z_l)$.
By the $\lambda$-lemma \cite[Theorem~4.1]{CD}, the map
$z_l\mapsto w_1(z_l)$ also has a quasiconformal extension.

Consequently the first map in the factorization
\[
     (z',z_l)\longmapsto (z',w_1(z_l))
                  \longmapsto (V(w_1(z_l),z'),w_1(z_l))
\]
preserves positivity of volume by Fubini, slicing at fixed $z'$.
Here $w_1$ depends continuously on $z'$ as well. This proves the
case $l=1$. For the second map take slices at fixed $w=w_1(z_l)$.
On each slice the induction hypothesis applies to the first $l-1$
equations with this $w$ fixed. Compactness ensures measurability of
the intermediate image and its slices. A second application of Fubini
proves the assertion for $\Theta$.
\end{proof}

\begin{proposition}\label{prop:good}
For every $\zeta\in E^k$ there is a positive-volume set of $v\in D_3^l$
for which the hypotheses of Proposition~\ref{prop:transfer} hold with
the assignment $\tau$ and all critical orbits pairwise disjoint.
For $l=0$ the assertion holds for the unique empty tuple.
\end{proposition}

\begin{proof}
Write $H_{i,v}=H_{i,U_n(\zeta,v),v}$ and let
\[
         A_i^*(v)=\overline{\{H_{i,v}^a(0):a\ge1\}} .
\]
For each $j>k$, with $i=\tau(j)$, the conditions we impose are
\begin{equation}\label{eq:good}
  v_{j-k}\in J_i(v),\qquad
  \dd\big(H_{i,v}^a(v_{j-k}),A_i^*(v)\big)\longrightarrow0
                     \quad (a\to\infty).
\end{equation}
In view of \eqref{eq:landing}, these conditions send the orbit of
$c_j$ to $X_i$, with its times divisible by $N$ approaching $A_{i,0}$.

We claim there is a holomorphic motion
$\psi_{i,v}:J_i(0)\to J_i(v)$ over $D_{64}^l$, conjugating the returns
and mapping $0$ to $0$. All periodic points of the restrictions are
repelling. Indeed, a repelling point of the model has a local inverse
branch of a return whose iterates converge to the point on a
neighborhood. This property persists under the local conjugacy and
implies repulsion by Cauchy's estimate. Periodic points of each fixed
period thus continue holomorphically without collisions. Continuation
cannot be lost at the boundary of a dynamical domain, since every
point of each periodic orbit stays in $D_3$ and any limit orbit
there lies in the interior of the domain of restriction. The parameter
polydisk is simply connected. The resulting motion of the periodic
points extends to the whole Julia set by density and the $\lambda$-lemma.
It is onto, since it contains all periodic points by reverse continuation.
It is a conjugacy by continuity. Each point of the filled Julia set has two preimages there, counted with multiplicity. Thus the critical point is the unique point with no distinct point having the same image. This proves the marking of
$0$ and hence of its orbit closure.

Apply Lemma~\ref{lem:motion} with $Z_{j-k}=J_{\tau(j)}(0)$ and
$h_{j-k}(v,z)=\psi_{\tau(j),v}(z)$. In each $Z_{j-k}$ almost every
point tends to $A_{\tau(j)}^*(0)$, and the motion transports this
property. In the product discard tuples for which two marked points
in the same model have intersecting forward orbits or a marked orbit
meets the orbit of $0$. This discards a null set by finite-to-one
iteration and Fubini, taking a countable union over pairs of times.
Take a compact subset of positive volume in the remaining set of
typical tuples. Its image under $\Theta$ has positive volume and
satisfies \eqref{eq:good}, with the stated collisions excluded in
the return dynamics.

Finally suppose $f^a(c_j)=f^b(c_h)$ for $j\ne h$. The assigned
attractors must agree, say with index $i$. Advance both sides by
the same times so that the left time tends to infinity along multiples
of $N$. The two orbits then approach $A_{i,0}$ and $A_{i,(b-a)\bmod N}$, respectively. Lemma~\ref{lem:separation} gives
$a\equiv b\pmod N$. This produces an excluded collision for the
return, using $0$ as the marked point for $c_i$. When $l=0$ the
original critical points already lie on disjoint cycles of minimal
sets, and no selection is needed.
\end{proof}

Since $M\mid N$, Proposition~\ref{prop:transfer} now proves
Theorem~\ref{thm:components}, completing also the proof of
Theorem~\ref{thm:equal}.

\section{Bifurcation support and dimension}\label{sec:support}

We must check that the parameters just found belong to $\suppb$.
Proximity to the initial postcritically finite map alone would give
no such conclusion.

\begin{lemma}\label{lem:support}
Fix $n$ as above and $\zeta\in E^k$. Every parameter in
\eqref{eq:graph} satisfying the membership conditions
$v_{j-k}\in J_{\tau(j)}(v)$, $j>k$, gives a class in $\suppb$.
\end{lemma}

\begin{proof}
First hold $\zeta$ fixed. For each extra landing point choose a nearby
repelling periodic point in the same $J_{\tau(j)}(v)$. Pull these
points back to the reference Julia sets by the inverse motions, then
apply the simultaneous selection $\Theta$ of Lemma~\ref{lem:motion}.
As the periodic points approach the original landing points, the
new parameter $v'$ approaches $v$, by continuity of the inverse
motions at fixed $v$ and of $\Theta$. At $v'$ the landing points
are themselves repelling periodic points for their respective returns.
Skip this step if $l=0$.

Now perturb $\zeta$ within $\M^k$. The selected periodic points
at $v'$ admit holomorphic continuation in the original parameters
$(u,v)$, by repulsion. Substituting \eqref{eq:graph} gives branches
continuous in the new model parameters and holomorphic in the
landing variables near $v'$. At the original $\zeta$ these are
the motion branches by local uniqueness. Their vector has derivative
in the landing variables of norm less than one at $v'$, by the estimate
in Lemma~\ref{lem:motion}. The derivative is continuous in the model
parameters by Cauchy's formula. Hence on a sufficiently small closed
ball about $v'$ this vector remains a contraction into that ball
under small perturbations of $\zeta$. The fixed points converge to
$v'$ as the perturbation goes to zero.

Choose these perturbations with each quadratic critical point strictly
preperiodic. Such parameters are dense in $\partial\M$ by
\cite[Theorem~4.6]{CD} and \cite[Proposition~2.1]{Univ}.
The first $k$ critical points are now strictly preperiodic by the
return conjugacies. The others land on repelling cycles. We have
therefore approximated the given map by strictly postcritically
finite maps. The number of distinct postcritical points of the
approximants tends to infinity, since arbitrarily long finite initial
segments of the first critical orbit of the limit have no repetitions.
Flexible Latt\`es maps have at most four postcritical points, the
branch values of a double quotient of a torus. The approximants
thus eventually belong to the set $X_d$ of \cite{BE}. Its closure
in moduli space equals $\suppb$ by their Main Theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dimension}]
Fix $0<s<\delta$ and take an $s$-Frostman probability measure $\nu$
on $E$. In $E^k\times D_3^l$ consider the tuples satisfying
\eqref{eq:good} and pairwise disjointness of critical orbits.
These conditions are Borel. Membership of a landing point in a
filled Julia set is given by countably many nonescape conditions,
and distance to the critical orbit closure is the infimum of the
distances to its individual orbit points. The collision tests are
also countable. By Proposition~\ref{prop:good} and Fubini the resulting
set has positive measure for $\nu^{\otimes k}\times\Leb_{2l}$, omitting
the last factor for $l=0$.

Restrict the product to this set and push it forward by
\eqref{eq:graph}. The inverse H\"older bound in
Lemma~\ref{lem:select} puts the preimage of each ball of radius
$\rho$ in a ball of radius $C\rho^{1/K_n}$ whenever it is nonempty.
The pushed measure thus gives such a ball mass at most
$C'\rho^{(ks+2l)/K_n}$. This proves a Hausdorff dimension lower
bound of $(ks+2l)/K_n$ for the image.
The parameter map of Proposition~\ref{prop:window} is locally
biholomorphic, so the same bound holds in the slice. It survives
passage to the finite quotient. Indeed, if the stabilizer has order $b$, the preimage of a quotient ball for an invariant metric is covered by at most $b$ balls of the same radius.

By Lemma~\ref{lem:support} and Section~\ref{sec:transfer} the
resulting classes belong to $O\cap\suppb\cap\mathcal E$.
We can take arbitrarily large $n$ in this same open set. Let
$K_n\to1$ and then $s\uparrow\delta$.
\end{proof}

\section{A variant of van Strien's symmetric construction}\label{sec:vs}

We return to the family in \cite[\S5]{VS}. The point of the following
variant is to retain the two high-order critical points and realize
quadratic dynamics one step farther along their orbits.

\begin{proposition}\label{prop:vs}
For every even $\ell\ge2$ there exist nonzero complex $a,b$ such that
\[
 P(z)=\int_0^z(1-t^2)^{\ell-1}\,dt,\qquad
 g_a=aP,\qquad h_b(w)=\frac{b^2w}{w^2+b^2},\qquad F=h_b\circ g_a
\]
give a rational map of degree $4\ell-2$ with $J(F)=\sph$.
The sets $\omega_F(1)$ and $\omega_F(-1)$ are disjoint null Cantor
sets whose basins are the two ergodic components of area. Each basin has area $1/2$ and meets every open disk in positive area.
\end{proposition}

\begin{proof}
Van Strien fixes $b^2=100$ and varies a real parameter. We vary the
outer scale as well. Let $I=P(1)$ and let $x>1$ be the unique
positive zero of $P$. Indeed $0<I<1$ and $P$ decreases strictly
to $-\infty$ on $(1,\infty)$. For $1<c<x$ set
\[
    s=\frac{I}{P(c)},\qquad b=c(s+s^{-1}),\qquad a=\frac b{P(c)}.
\]
Here $s>1$ increases strictly with positive derivative, and $b$
increases from $2$ to infinity with $b'>0$. Choose $c_0$ so that $b(c_0)=2x$ and
extend $c$ to a small complex disk about $c_0$. For $F_c=h_b\circ g_a$
we have identically
\[
   g_a(1)=bs,\qquad F_c(1)=c,\qquad g_a(c)=b,\qquad F_c(c)=b/2 .
\]
The points $\pm1$ have local degree $\ell$. All points of
$g_a^{-1}(\{\pm b\})$, including $\pm c$, are simple critical points
of $F_c$, since $\pm b$ avoid the finite critical values $\pm bs$
of $g_a$. Finally infinity has local degree $2\ell-1$ and maps to
the repelling fixed point $0$ of multiplier $a$. This exhausts the
critical points.

At $c_0$ the orbit of $1$ is $1\mapsto c_0\mapsto x\mapsto0$.
Since $F_c(x)=0$ identically and $P'(x)\ne0$, the marked point
$c$ is a simple critical point of $G_c=F_c^2$ and
\[
    \left.\frac{d}{dc}G_c(c)\right|_{c_0}
           =\tfrac12 a(c_0)P'(x)b'(c_0)\ne0 .
\]
Thus its critical value crosses the repelling fixed point $0$.
Although $c_0$ is a critical value of $F_{c_0}$, it has a regular
preimage $y$ given by $g_a(y)=b/s$ at this parameter.
No point of the postcritical set $\{0,\pm c_0,\pm x\}$ maps to
$c_0$. Hence $y$ lies outside that set, so all its backward paths
are regular. Taking paths to $c_0$ of even length gives infinitely
many unramified preimages under $G_{c_0}$.

Apply \cite[Theorem~4.1]{Univ} to $(G_c,c)$ with $\zeta\in E$.
The return $F_c^{2n}$ has a copy about $c$, and odd symmetry gives
a disjoint copy about $-c$. All the finite critical values belong
to the resulting two cycles of minimal sets or equal $0$. Proposition
\ref{prop:transfer} applies, and $F_c(\pm1)=\pm c$ identifies the
two attractors.
\end{proof}

\subsection*{The substitution proposed in 2010}
To implement van Strien's suggestion \cite{VSsurvey}, choose an
infinitely satellite renormalizable quadratic with positive-area
Julia set by \cite[Theorem~3]{BC}. Its filled Julia set has empty
interior by \cite[Theorem~8.1]{CD}, so it coincides with the Julia set.
We obtain full-sphere nonergodicity with two intermingled basins of
full-area union. Here the targets are cycles of filled Julia sets.
The null Cantor attractors and the exact ergodic count in
Proposition~\ref{prop:vs} use the additional properties in
Section~\ref{sec:transfer}.

For this argument we choose the return so that all intermediate images
of the two filled Julia sets miss neighborhoods of both initial sets.
We spell out the choice using the construction in
\cite[Theorem~3.1, equations (3.4)--(3.11)]{Univ}.
Choose a small linearization disk $W$ for $G_{c_0}$ about $0$
with both $W$ and $F_{c_0}(W)$ away from $\pm c_0$.
Choose in it an unramified preimage of $c_0$ under a fixed iterate
of $G_{c_0}$, possible by the density of such preimages in the Julia
set. The finite path from this point to $c_0$ avoids $\pm c_0$ until
the last step, even at intermediate $F_{c_0}$ times, since both
points subsequently land at $0$. The same finite exclusions hold
on small neighborhoods under parameter continuation.

In the cited construction the first $G_c$ image of the rescaled
disk enters the linearization chart. In the linearizing coordinate
the chosen preimage is $1$ and the multiplier is $\lambda_c$.
After $h$ further steps the rescaled disk has image $1+o(1)$
uniformly for bounded rescaled parameters and arguments, by
\cite[(3.10)--(3.11) and the estimates following them]{Univ}.
At the preceding steps the images are
$\lambda_c^{-j}(1+o(1))$, $1\le j\le h$. Thus this whole part
stays in the chart, which can be chosen with room around the
chosen preimage. The first $F_c$ image was near $x$. The last
finite part follows the path above. Shrinking the original two
critical neighborhoods and then taking $h$ large gives the claimed
avoidance, also for the negative copy.

Write $F=F_c$, with return time $N$, and let $K_\pm$ be the two
filled Julia sets. The sets $F^j(K_\pm)$, $0\le j<N$, are pairwise
disjoint by advancing the larger index to zero. They lie in $J(F)$
by density of repelling periodic points on the Julia set of a
polynomial-like map \cite[discussion after Theorem~5.7]{CD}.
Let $S_\pm$ be the respective unions and $S=S_+\cup S_-\cup\{0\}$.
Then $\Pcal(F)\subseteq S\subseteq J(F)$. The point $0$ is disjoint
from the other phases since it is fixed and misses $K_\pm$.

There is an open neighborhood $D$ of $S$ such that any orbit staying
in $D$ lands on $S$. Choose small disjoint neighborhoods of the
phases and of $0$ whose images miss all but the respective successor
neighborhoods. At phase zero use neighborhoods inside the domains
of restriction. An orbit staying in their union either stays near
the repelling point $0$, hence equals $0$, or enters a filled Julia
set by the definition of that set.

All critical points lie in $J(F)$ by complete invariance, excluding
attracting and parabolic basins. If $L$ is a rotation domain of period
$q$, then $\partial L\subseteq\Pcal(F)$. Thus
$D'=\bigcap_{j=0}^{q-1}F^{-j}D$ contains $\partial L$ and
$L\setminus D'$ is compact. In rotation coordinates take a concentric
circle near the outer end missing this compact set. It stays in $D'$
under $F^q$, so its entire forward orbit stays in $D$, which would
force points of $L$ into $J(F)$. This excludes rotation domains and
gives $J(F)=\sph$. The two completely invariant sets
$\{z:\omega_F(z)\subseteq S_\pm\}$ contain $K_\pm$ respectively.
They give nonergodicity, and \cite[Theorem~3.9]{CD} and the
exhaustion argument of Proposition~\ref{prop:transfer} give full
area of their union and intermingling.

\end{document}